\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage[expansion=false]{microtype}
\usepackage[margin=27mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Alexandr Martinevski},pdftitle={Fourier dependence maxima of prescribed odd degree in Gaussian scale mixtures}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\TV}{\operatorname{TV}}

\title{Fourier dependence maxima of prescribed odd degree\\
in Gaussian scale mixtures}
\author{Alexandr Martinevski\\
\small Independent Researcher, Lithuania\\
\small \href{mailto:math@a-martinevski.com}{\texttt{math@a-martinevski.com}}\\
\small ORCID: \href{https://orcid.org/0009-0000-4230-4414}{0009-0000-4230-4414}}
\date{\normalsize 27 December 2026\\[4pt]\small DOI\enspace\href{https://doi.org/10.5281/zenodo.25674199}{10.5281/zenodo.25674199}}
\hypersetup{bookmarksopen=false,pdfdisplaydoctitle=true,pdfcreator={},pdfproducer={}}
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\AddToHook{cmd/thebibliography/after}{\addcontentsline{toc}{section}{References}}
\begin{document}
\maketitle
\begin{abstract}
For each odd integer \(N=2M-1\ge5\) we construct a bivariate
Gaussian scale mixture whose uniform Fourier dependence measure
has degree \(N\) over \(\Q\). The \(M+1\) mixing probabilities
are positive and rational, with a common denominator at most \(10M-3\).
At a maximizing frequency pair \((t_1,t_2)\), the two numbers
\(e^{-t_i^2/2}\) coincide. Their common value and the maximum
generate the same number field, whose normal closure has Galois
group \(S_N\). Every nonzero rational redistribution of mass gives
a directional derivative generating this field. In fact, \(1\), the
maximum and its \(M\) coordinate derivatives on the simplex are
linearly independent over \(\Q\). Congruences at \(2\) and \(3\)
extend the field and independence results to a dense family.
We determine the least denominator in this family and show that
it equals \(10M-3\) for infinitely many \(M\).
We determine the exact modulus of continuity in total variation of
the mixing law. The supremum is unchanged within the dense family,
where it is unattained at every positive radius.
\end{abstract}

\section{The degree of a maximum}\label{sec:introduction}

How large can the algebraic degree of a dependence measure be for
a pair of real random variables? Consider a finite mixture of
centred Gaussian laws. Within each component the coordinates are
independent and have a common variance. We choose these variances to be consecutive
integers and assign them rational probabilities. Even with this
restriction, the exact dependence maximum can have any prescribed
odd degree from five onwards. A single derivative with respect to the
mixing probabilities can already recover its entire number field.

For \(X=(X_1,X_2)\) with law \(P\) on \(\R^2\) write
\(\varphi_P(t)=\E_P\exp(i\langle t,X\rangle)\), with \(P_1,P_2\)
its marginals. Define
\begin{equation}\label{eq:defect}
 \Delta_P(t)=\varphi_P(t)-\varphi_{P_1}(t_1)\varphi_{P_2}(t_2),
 \qquad D_2(P)=\sup_{t\in\R^2}|\Delta_P(t)|.
\end{equation}
This is the population uniform Fourier dependence measure of
Daniu\v{s}is et al.\ \cite[Definition~1]{Daniusis}.
Distance covariance uses a weighted integral of the squared modulus
of the same difference \cite{SRB}. The pointwise bounds in
\cite{Martinevski} address the possible size of a factorization
defect. Here \(P\) is fixed and only the two frequencies vary.

\subsection{The model}
Let \(\mathcal S_M\) be the closed probability simplex on
\(\{0,\ldots,M\}\), where \(M\ge1\). Given \(p\in\mathcal S_M\), put
\begin{equation}\label{eq:source}
 \Pr(K=j)=p_j,\qquad W=1+K,\qquad
 X_1=\sqrt W Z_1,\qquad X_2=\sqrt W Z_2 ,
\end{equation}
where \(Z_1,Z_2,K\) are independent and the two \(Z_i\) are
standard normal. This is a finite normal variance mixture in the
sense of \cite[eq.~(1) of the preprint]{Hintz}. Its density is smooth and strictly
positive. Its coordinates have zero covariance, but their squares
have covariance \(\Var W\).
Write \(P_p\) for the law of \((X_1,X_2)\) and \(D(p)=D_2(P_p)\). Define
\begin{equation}\label{eq:profile}
 F(X)=\sum_{j=0}^M p_j X^j,\qquad
 H_p(u)=u^2\big(F(u^2)-F(u)^2\big)=\Var_p(u^W).
\end{equation}
The letter \(X\) in a polynomial denotes an indeterminate.
Section~\ref{sec:reduction} proves \(D(p)=\max_{[0,1]}H_p\).

An equation for a maximizing point need not give the degree of
the maximum. Distinct roots can yield the same value. We choose
the weights so that the Galois group acts as the full symmetric
group on the roots of the interior stationary equation. A single
collision would give a constant \(c\) for which \(H_p-c\) has
more zeros, counted with multiplicity, than its degree allows.

For a rational law \(p\), let \(h(p)\) be the least positive
integer \(h\) such that every \(hp_j\) is an integer. A construction
by integer weights gives an upper bound on \(h(p)\). A common
factor of the weights can make the actual denominator smaller.

\begin{theorem}[Prescribed degree]\label{thm:main}
For every \(M\ge3\), put \(N=2M-1\). The positive integers
\(b_0,\ldots,b_M\) and \(L\) of Section~\ref{sec:weights} satisfy
\(S_b=\sum b_j\le10M-3\). For all nonnegative integers \(z_j\) let
\[
 w_j=b_j+Lz_j,\qquad S=\sum w_j,\qquad p_j=w_j/S.
\]
Then \(H_p\) has a unique maximizer \(u_*\in(0,1)\), and
\begin{equation}\label{eq:fields}
 \Q(D(p))=\Q(u_*),\qquad [\Q(D(p)):\Q]=N .
\end{equation}
The normal closure has Galois group \(S_N\).

Let \(\mathcal A_M\) consist of the laws obtained above as \(z\)
varies. Let \(H_{\min}(M)\) be the minimum of \(h(p)\) over all
strictly positive rational laws on this support with a unique
maximizer of \(H_p\) on \([0,1]\), the field properties \eqref{eq:fields}
and normal closure group \(S_N\). Then
\[
 M+1\le H_{\min}(M)\le\min_{p\in\mathcal A_M}h(p)=S_b\le10M-3 .
\]
Within \(\mathcal A_M\) only \(b/S_b\) attains the minimum.
The equality \(S_b=10M-3\) holds exactly when
\(M=2^{2j+1}-1\) for an integer \(j\ge1\).
\end{theorem}

The base law gives a small denominator. Varying the weights
independently in their residue classes makes \(\mathcal A_M\)
dense in \(\mathcal S_M\) by Proposition~\ref{prop:density}.
The equality cases for \(S_b\) concern this particular family.

How much of this field can we recover by moving mass between
two components? Write \(e_j\) for the vertices of the simplex.
For a real direction \(d\) with \(\sum d_j=0\) put
\(\partial_dD(p)=\frac{d}{dh}D(p+hd)|_{h=0}\).
Uniqueness lets us differentiate the profile at the fixed point
\(u_*\). The resulting polynomials vanish to order at least two
at both endpoints. These zeros constrain the coefficients of any
rational relation after reduction modulo \(2\).

\begin{theorem}[Value and first derivatives]\label{thm:response}
For \(M\ge3\) and \(p\in\mathcal A_M\) the following \(M+2\) numbers in
\(\Q(u_*)\) are linearly independent over \(\Q\):
\begin{equation}\label{eq:basis}
 1,\quad D(p),\quad
 \partial_{e_1-e_0}D(p),\ \ldots,\ \partial_{e_M-e_0}D(p).
\end{equation}
Every nonzero rational direction \(d\) with \(\sum d_j=0\) satisfies
\(\Q(\partial_dD(p))=\Q(D(p))\).
\end{theorem}

Moving mass from variance \(1\) to variance \(2\) already gives a
derivative of full degree \(2M-1\). For \(M=3\) the elements in
\eqref{eq:basis} form a basis. For \(M>3\) the list has
fewer than \(2M-1\) entries.

How much can the value itself change under a finite transfer of
mass? As \(W\) ranges from \(1\) to \(M+1\), the extreme values
of \(u^W\) differ by \(u(1-u^M)\). Maximizing the square of this
difference over \(u\) gives the scale of the answer.
Splitting two laws into their common and remaining parts determines
the dependence on the amount of mass moved.
Set \(\TV(p,q)=\frac12\sum_j|p_j-q_j|\) and
\[
 C_M=\frac{M^2}{(M+1)^{2+2/M}},\qquad
 \beta(\varepsilon)=t(1-t),\qquad t=\min\{\varepsilon,1/2\}.
\]
\begin{theorem}[Exact modulus]\label{thm:modulus}
For \(M\ge1\) and \(\varepsilon\ge0\),
\begin{equation}\label{eq:modulus}
 \sup_{\substack{p,q\in\mathcal S_M\\\TV(p,q)\le\varepsilon}}
       |D(p)-D(q)|=C_M\beta(\varepsilon).
\end{equation}
For \(M\ge3\) the same supremum holds with both \(p,q\) in
\(\mathcal A_M\). In that family no pair attains the supremum for
\(\varepsilon>0\). In both settings \(C_M\) is the optimal
Lipschitz constant.
\end{theorem}

On the closed simplex a point mass and a mixture of the two
endpoint variances realize the bound. Inside \(\mathcal A_M\) we
can approach this pair while keeping the prescribed distance
constraint. Thus exact field recovery and sharp control of the
value hold for the same family.

\subsection{Relation to algebraic optimization}
Nie and Ranestad \cite{NieRanestad} count critical points of generic
polynomial optimization problems. Rostalski and Sturmfels
\cite[Theorem~3.2]{RostalskiSturmfels} treat the algebraic degree
of the optimal value function for a linear objective on a smooth,
irreducible real algebraic variety with compact real locus. The distinction between a problem and
a chosen output also arises in the Galois-theoretic approach of
Duff \cite{Duff}. Kalra and Kocharovsky \cite{KalraKocharovsky}
report a degree-twelve Galois obstruction in an optimization problem for two-mode
Gaussian states. In the present problem we must retain the degree
after specifying all probabilities as positive rational numbers.

The arithmetic of critical values has other formulations. For
example, Naccarato \cite{Naccarato} studies quartics sharing critical
values. Our question is whether one polynomial separates the roots
of its own critical factor. Explicit polynomials with large Galois
groups can have very small coefficients, as illustrated by
\(X^n-X-1\) \cite{NartVila,Conrad}. Here the bound is on the
denominator of a probability vector. Its coefficients enter the
stationary equation through constrained pairwise products.

The proof starts with a single variance profile in
Section~\ref{sec:reduction}. Sections~\ref{sec:weights}
and~\ref{sec:local} construct the weights and determine the
permutation group. Sections~\ref{sec:field} and~\ref{sec:responses}
then ask which information survives passage from the critical
point to its value and derivatives. Section~\ref{sec:stability}
returns to the variance profile to compare different laws.

\section{Reduction over all frequencies}\label{sec:reduction}

Conditioning on the common variance turns the Fourier defect
into a covariance. At a fixed product of the two exponential
factors the joint term stays constant. Cauchy--Schwarz minimizes
the product of the marginal terms when the factors coincide.
Its equality condition also identifies all maximizing pairs.

\begin{proposition}\label{prop:global}
For every \(p\in\mathcal S_M\) we have
\(D(p)=\max_{0\le u\le1}H_p(u)\). For a nonconstant \(W\) this
maximum is positive and all maximizing pairs have
\(|t_1|=|t_2|=\sqrt{-2\log u}\) for some maximizing \(u\in(0,1)\).
\end{proposition}
\begin{proof}
Put \(a=\exp(-t_1^2/2)\), \(b=\exp(-t_2^2/2)\).
Conditioning on \(W\) gives \(\Delta_{P_p}(t)=\Cov(a^W,b^W)\).
If \(W\) is constant, the defect vanishes identically. Otherwise the
covariance is nonnegative, since twice its value is
\(\E[(a^W-a^{W'})(b^W-b^{W'})]\) for an independent copy \(W'\).
Putting \(v=\sqrt{ab}\), Cauchy--Schwarz gives
\[
  \E a^W\,\E b^W\ge(\E v^W)^2,\qquad
  \Cov(a^W,b^W)\le\E v^{2W}-(\E v^W)^2=H_p(v).
\]
Equality requires \(a^{W/2}\) and \(b^{W/2}\) to be proportional,
hence \(a=b\) since \(W\) has at least two support points.
The profile vanishes at both endpoints and is positive in the
interior. Every interior \(v\) is realized by \(a=b=v\).
\end{proof}

For a nonconstant mixture it now suffices to study the interior
zeros of \(H_p'\). The two endpoint zeros of the derivative are
present for every choice of weights and can be removed.
\section{Positive weights from two fixed primes}\label{sec:weights}

We want the remaining factor of \(H_p'\) to be irreducible
while the probabilities have a small common denominator.
We can keep the weights small by dividing the work between two
primes. At \(2\) we leave only one possible split into factor
degrees. At \(3\) we rule it out. The same local data will also
determine the permutation group.

\subsection{How the weights enter the polynomial}

Write \(p_j=w_j/S\) with \(w_j\) positive integers and
\(S=\sum_{j=0}^M w_j\). The pair formula for a variance gives
\[
 S^2H_p(X)=\sum_{0\le i<j\le M} w_iw_j(X^{i+1}-X^{j+1})^2 .
\]
Differentiating each square and taking out its common factors gives
\begin{align}
 G(X)&=\frac{S^2 H_p'(X)}{2X(X-1)}
     =\sum_{i<j} w_iw_j P_{ij}(X),\qquad g(X)=G(X)/2,
     \label{eq:pairG}\\
 P_{ij}(X)&=X^{2i}(1+X+\cdots+X^{j-i-1})
                  \big((j+1)X^{j-i}-(i+1)\big). \notag
\end{align}
When exactly one weight is odd, every product \(w_iw_j\) is even,
so \(g\in\Z[X]\). With \(N=2M-1\) and \(g_r=[X^r]g\), we have
\begin{equation}\label{eq:endsG}
 \begin{aligned}
  2g_0&=-w_0(S-w_0), & 2g_N&=(M+1)w_M(S-w_M),\\
  2(g_N-g_{N-1})&=(2M+1)w_Mw_{M-1}.
 \end{aligned}
\end{equation}
Indeed, \(\deg P_{ij}=2j-1\), and the top two coefficients agree
for \(j=M\) unless \(i=M-1\). In particular \(\deg g=N\).
Two features will reduce the cost of the construction. The polynomial
\(P_{ij}\) is even coefficientwise if \(i,j\) are both odd, and
\(P_{i,i+1}=X^{2i}((i+2)X-(i+1))\) reduces to a monomial modulo \(2\).

\subsection{The construction}\label{subsec:weights}

To obtain a single monomial modulo \(2\), we let one adjacent
pair survive. We choose the largest odd \(r\) with \(r+1<M\),
leaving the last weight free to control the leading coefficient.
For \(M\ge3\) put
\[
 T=\begin{cases}
      2^{v_2(M+1)}& M\ \text{odd},\\
      4& M\ \text{even},
    \end{cases}
 \qquad
 r=\begin{cases}
      M-2& M\ \text{odd},\\
      M-3& M\ \text{even}.
    \end{cases}
\]
Here \(v_\ell\) is the valuation with \(v_\ell(\ell)=1\).
The surviving monomial will have degree \(2r+1\), just two
or four below \(N\). We choose \(T\) so that the last side of the
Newton polygon has odd height, coprime to this gap.
We first specify a base vector \(b=(b_0,\ldots,b_M)\).
Take \(b_0=12\) for \(M\ge4\), \(b_0=4\) for \(M=3\), and \(b_M=T\).
For \(1\le j<M\), choose the least positive \(b_j\) satisfying the
following two prescriptions.

\smallskip
\noindent\emph{At \(2\).}
Make \(b_r\) odd and \(b_{r+1}\equiv2\pmod4\). For all other interior
indices take \(b_j\equiv0\pmod4\) if \(j\) is even, and
\(b_j\equiv0\pmod2\) if \(j\) is odd. The distinguished pair starts at
the odd index \(r\). It will give the only surviving term of \(g\bmod2\).

\smallskip
\noindent\emph{At \(3\).}
Choose the row below, put \(a=M-d\), and set
\[
 b_j\equiv0\pmod3\quad(j<a),\qquad
 (b_a,\ldots,b_M)\equiv T(v_0,\ldots,v_d)\pmod3 .
\]
The rule agrees with both endpoints, including \(a=0\) when \(M=3\).
The last column records the resulting factor in \(G\bmod3\), derived
below.
\begin{center}
\small
\begin{tabular}{@{}lcccl@{}}
\toprule
Condition on \(M\) & \(d\) & \(a\bmod3\) & \((v_0,\ldots,v_d)\) & \(R(X)\)\\
\midrule
\(M\equiv2\pmod3\) & 1 & 1 & \((1,1)\) & \(1\)\\
\(M\equiv0\pmod3\), even & 2 & 1 & \((1,0,1)\) & \(1+X+X^2+X^3\)\\
\(M\equiv1\pmod3\) & 3 & 1 & \((1,1,2,1)\) & \(1-X^4-X^5\)\\
\(M\equiv0\pmod3\), odd & 3 & 0 & \((1,2,1,1)\) & \(X^5-X-1\)\\
\bottomrule
\end{tabular}
\end{center}
The zero residues force a factor \(X^{2a}\). For even \(M\) we
choose the shortest tail with \(d\ge1\) and \(a\equiv1\pmod3\), so
that inertia can supply a cycle of even length \(2a\) prime to \(3\).
For odd \(M\) divisible by \(3\), the second row would leave a
quadratic factor. The last row replaces that obstruction by an
irreducible quintic. Since \(T^2\equiv1\pmod3\), scaling the
tail by \(T\) matches the last weight without changing any pair
product modulo \(3\).

The Chinese remainder theorem determines an interior weight
modulo \(6\) at an odd index and modulo \(12\) at an even index.
Taking the least positive representatives bounds the base sum.
We also need the local arguments to survive independent increases
of the weights. This determines the following choice of step.

\begin{proposition}\label{prop:source}
The base sum \(S_b=\sum_{j=0}^M b_j\) satisfies \(S_b\le10M-3\).
For all weights of the form
\begin{equation}\label{eq:sourceclass}
 L=9\max\{8,2T\},\qquad
 w_j=b_j+Lz_j,\qquad z_j\in\Z_{\ge0},
\end{equation}
the polynomial \(g\) in \eqref{eq:pairG} is irreducible over \(\Q\),
and its splitting field over \(\Q\) has Galois group \(S_N\) on the
roots.
\end{proposition}

For a weight of valuation \(e\) at a prime \(\ell\), adding a
multiple of \(\ell^{e+1}\) preserves that valuation. In
\eqref{eq:sourceclass} the factor \(8\) preserves \(v_2(w_0)\)
and the interior conditions at \(2\), while \(2T\) preserves
\(v_2(w_M)\). The factor \(9\) preserves the entire pattern
modulo \(3\) and, for \(M\ge4\), the equality \(v_3(w_0)=1\).
The factor \(8\) will also be useful in the quintic case of
Section~\ref{sec:responses}.

Only the base law needs a small denominator. Each ordinary pair
of consecutive indices costs at most \(12+6\). Separating the
last few weights makes the contribution of \(T\) explicit.

\begin{lemma}\label{lem:basecost}
For even \(M\) one has \(S_b\le9M-1\). For odd \(M\) one has
\(S_b\le9M-2+T\).
\end{lemma}
\begin{proof}
A pair of ordinary consecutive indices with zero residues modulo \(3\)
costs \(12+6=18\), which explains the coefficient \(9\).
If \(M\) is even, indices \(0,\ldots,M-4\) contribute
\(18(M-4)/2+12=9M-24\).
Since \(T=4\equiv1\pmod3\), the last four weights are at most
\(3,10,6,4\), respectively. This gives the first bound.

For odd \(M\ge5\), the indices \(0,\ldots,M-3\) contribute at most
\(18(M-3)/2+12=9M-15\). The remaining weights are at most \(5,10,T\).
When \(d=3\), the nonzero residue at \(M-3\) lowers its bound from
\(12\) to \(8\). When \(d=1\), the weight at \(M-2\) is \(3\) instead
of the upper bound \(5\). Either way we save at least two units.
For \(M=3\) the vector \((4,5,10,4)\) has sum \(23\).
\end{proof}

\subsection{The cost of the base law and its extensions}
For odd \(M\) with \(T<M+1\), the odd part of \(M+1\) is at
least three. Thus \(M\ge5\) and \(T\le(M+1)/3\le M-3\).
The lemma gives \(S_b\le10M-5\). For even \(M\) the bound
\(9M-1\) is strictly below \(10M-3\). It remains to take
\(M+1=T=2^e\). If \(e\) is even then \(M\equiv0\pmod3\),
and if \(e\) is odd then \(M\equiv1\pmod3\). In the two cases
the last four weights are respectively \((4,5,10,T)\) and
\((8,5,10,T)\). The preceding pairs contribute \(9(M-3)\),
including the empty prefix at \(M=3\). Hence the totals are
\(10M-7\) and \(10M-3\), respectively.

Could cancellation in a larger vector yield a smaller denominator?
Let \(q\) be the greatest common divisor of the weights \(w_j\) in
\eqref{eq:sourceclass}, and put \(c_j=w_j/q\). The least common
denominator is \(\sum c_j\) by B\'ezout's identity. Since \(w_r\)
is odd and \(3\nmid w_M\), we have \(\gcd(q,L)=1\).
For \(i=0,M\) we have \(6b_i\mid L\). Since \(q\) is coprime
to \(b_i\), the identity \(qc_i=b_i+Lz_i\) gives \(b_i\mid c_i\)
and \(c_i/b_i\equiv q^{-1}\equiv q\pmod6\).
At interior indices division by an odd number preserves parity
and both even residue classes modulo \(4\).

If \(q\equiv1\pmod6\), the conditions at \(3\) also survive,
so \(c_j\ge b_j\) by the choice of representatives.
If \(q\equiv5\pmod6\), the two endpoints together increase
by at least \(4(b_0+b_M)\ge32\). Only interior indices with
\(3\nmid b_j\) can lose weight. There are at most three of them,
each with \(b_j\le10\). Indeed, at an odd index \(b_j\le6\),
and at an even index \(b_j\) is even, at most \(12\), and cannot
equal \(12\) if \(3\nmid b_j\). As \(c_j\ge1\), the combined
loss is at most \(3(10-1)=27\). Equality in
\(\sum c_j\ge S_b\) therefore requires \(c=b\). Conversely,
\(b\) is primitive since \(b_M\) is a power of two and \(b_r\)
is odd. Thus \(h(b/S_b)=S_b\).

The minimizing law has many representations. If \(c=b\), then
\((q-1)b=Lz\). Primitivity gives \(L\mid q-1\), hence \(z=tb\)
for some integer \(t\ge0\). Conversely, these parameters give
\(w=(1+Lt)b\), which always normalizes to \(b/S_b\).

The first four base laws illustrate the two possible gaps
and the different tails at \(3\).
\[
\begin{array}{cclc}
\toprule
 M & N & b & S_b\\
\midrule
 3&5 &(4,5,10,4)&23\\
 4&7 &(12,1,10,2,4)&29\\
 5&9 &(12,6,12,3,2,2)&37\\
 6&11&(12,6,12,3,10,6,4)&53\\
\bottomrule
\end{array}
\]

\section{From local orbits to the symmetric group}\label{sec:local}

We prove the Galois assertion of Proposition~\ref{prop:source}.
At \(2\) the orbit lengths force a factor of degree \(k\in\{2,4\}\)
in any proper factorization. The cyclic action on the odd orbit
then yields a nonidentity permutation moving at most \(k\) roots.
At \(3\) we rule out that factor degree and, for even \(M\),
obtain an odd permutation.

\subsection{The local argument}

We use the lower Newton polygon of a polynomial over \(\Q_\ell\).
A side of horizontal length \(s\) and slope \(-h/s\) accounts for
exactly \(s\) roots of valuation \(h/s\), counted with multiplicity
\cite[Theorem~2.3(2)]{GajekTomer}. To restrict the degrees of
rational factors we need to know which roots must stay together.
The product over an inertia orbit has integral valuation. When
the slope is in lowest terms with denominator \(s\), this leaves
room for only one orbit on the side.

\begin{lemma}\label{lem:inertialength}
Suppose \(\gcd(h,s)=1\). The \(s\) roots from that side are distinct
and form a single orbit under inertia. If \(\ell\nmid s\), the
inertia action on these roots is cyclic and contains an \(s\)-cycle.
\end{lemma}
\begin{proof}
In the local splitting field let \(I\) denote inertia and \(P\)
wild inertia. The fixed field of \(I\) is unramified,
\(P\) is a normal \(\ell\)-subgroup of \(I\), and \(I/P\) is cyclic
of order prime to \(\ell\) \cite[Tags 09EE and 09EH]{Stacks}.
For any root on the side, the product of the distinct elements of its
\(I\)-orbit has integral valuation because it is fixed by \(I\).
The valuation is the orbit size times \(h/s\). Thus the orbit size
is divisible by \(s\), and the side accounts for only \(s\) roots.
If \(\ell\nmid s\), the \(P\)-orbits all have the same size by
normality. Their size is a power of \(\ell\) dividing \(s\), hence
one. The transitive action then factors through the cyclic group
\(I/P\).
\end{proof}

A rational factor must therefore take all the roots on such a
side or none of them. When the side length is prime to \(\ell\)
we also know the cycle type on these roots.

We view each local Galois group as a subgroup of the global group
by fixing an embedding of the global splitting field into
\(\overline{\Q}_\ell\) and restricting local automorphisms to the
field generated over \(\Q\) by the roots.

\subsection{Two orbits at 2}

Put \(m=2r+1\) and \(k=N-m\), so \(k=2\) for odd \(M\) and \(k=4\)
for even \(M\). We claim that the lower polygon of \(g\) at \(2\)
has vertices
\[
 (0,1),\qquad(m,0),\qquad (N,h),\qquad
 h=\begin{cases}
  2v_2(M+1)-1& M\ \text{odd},\\
  1& M\ \text{even}.
 \end{cases}
\]
Indeed \(g\equiv X^m\pmod2\). In \eqref{eq:pairG}, two even weights
give zero after division by \(2\) and reduction. Pairing the odd weight at \(r\)
with a weight at a different odd index makes every coefficient
of \(P_{ij}\) even. Among even indices, only \(r+1\) has a
weight of valuation one. The reduced pair is therefore
\(P_{r,r+1}\equiv X^{2r+1}\pmod2\).

The endpoint valuations follow from \eqref{eq:endsG}, since
\(S\) is odd and both endpoint weights are even. For even \(M\),
\(v_2(w_M)=2\) gives height one and removes the pair \((r,M)\)
modulo \(2\). Every intermediate point other than \((m,0)\)
has ordinate at least one, strictly above its side.

For odd \(M\), put \(e=v_2(M+1)\). If \(v_2(w_M)=t\ge1\),
then \(v_2(w_{M-1})=1\) and \eqref{eq:endsG} give
\(v_2(g_N)=e+t-1\) and \(v_2(g_{N-1})\ge t\).
Our choice \(t=e\) makes the height \(2e-1\) odd and places the
only intermediate point on this horizontal interval at least
half a unit above the side, even when \(e=1\).

Both slopes have reduced denominators equal to their horizontal
lengths. Lemma~\ref{lem:inertialength} gives inertia orbits \(U,V\)
of sizes \(k,m\), respectively. Thus any proper factorization over
\(\Q\) must have degrees \(k,m\).

\subsection{Excluding the remaining factorization at 3}

A rational factor would have to be a union of orbits of the
local Galois group at \(3\) as well. It suffices to exclude a
union of size \(k\), since a split at \(2\) requires both parts.

Use \(G=2g\) at this prime. We have
\(\overline G=X^{2a}R\) in \(\F_3[X]\), with \(R\) as in the
table in Section~\ref{subsec:weights}. To see this, put
\(A(X)=\sum_{j=0}^d v_jX^j\) and \(s=A(1)\). The common multiplier
\(T\) disappears because \(T^2\equiv1\pmod3\). Expanding the pair
formula and cancelling \(X^{2a}\) gives
\[
 (X-1)R(X)=s\sum_{j=0}^d(a+j+1)v_jX^{2j}
             -A(X)\big((a+1)A(X)+XA'(X)\big)
 \quad\text{in }\F_3[X].
\]
The first two rows each use one pair. In the last two rows the
right sides are respectively \(-1+X+X^4-X^6\) and
\(1-X^2-X^5+X^6\), yielding the displayed quintics.

In every row \(v_0=v_d=1\) and \(s=2\) in \(\F_3\). In
particular \(R(0)=-(a+1)v_0(s-v_0)=-(a+1)\ne0\).

Both quintics are irreducible over \(\F_3\). A reducible quintic
would have a linear or quadratic factor and hence a zero in \(\F_9\).
Zero itself is excluded. For \(x\in\F_9^\times\), if \(x^4=1\) the
two values are \(-x,-1\). If \(x^4=-1\), both are \(x-1\), which
cannot vanish in that case. The cubic in the second row factors as
\((1+X)(1+X^2)\) with distinct roots over \(\overline{\F}_3\).

For \(M=3\), the last row gives an irreducible reduction of full
degree. For \(M\ge4\), we have \(s=2\) in \(\F_3\), so \(S\) is
a unit at \(3\). Since \(v_3(w_0)=1\), formula \eqref{eq:endsG}
gives \(v_3(G(0))=1\). The first side runs from \((0,1)\) to
\((2a,0)\), as \(R(0)\ne0\). Its \(2a\) roots form one inertia orbit
by Lemma~\ref{lem:inertialength}. They form a full local Galois
orbit since the valuation is invariant under the local group.
Each nonzero root of \(R\) is
simple and lifts by Hensel's lemma to an unramified extension
\cite[Tags 04GG and 04GK]{Stacks}.
In a quintic row inertia fixes each of the five lifts. They
form a single orbit for the local Galois group, since reduction
realizes the residue field action
\cite[Tag 09ED]{Stacks}. In the first row the reduced degree
drops by one. The \(2a=N-1\) roots on the first side form an
invariant set, so the remaining root is fixed by the local group.

For \(M=4\), the two orbit sizes at \(2\) are \(3,4\), whereas
at \(3\) the orbit of size \(2a=2\) and the quintic give \(2,5\).
Thus the two lists of possible proper factor degrees are disjoint. For \(M\ge5\), the table gives
\(2a>k\). Indeed for \(M=5,6\) we have \(2a=8\), and for \(M\ge7\)
we have \(2a\ge 2M-6\). Outside this orbit the first row leaves
one point, the second leaves three with \(k=4\), and each of the
last two leaves five inertia orbits of size one but a single local Galois
orbit of size five. No union of local Galois orbits has size \(k\), proving irreducibility over \(\Q\).

For even \(M\), \(a\equiv1\pmod3\), so \(3\nmid 2a\).
Lemma~\ref{lem:inertialength} gives a \(2a\)-cycle at \(3\).
Inertia fixes all other roots since they are unramified lifts
or, in the first row, the single remaining root.
This is an odd permutation, and for \(M=4\) it is a transposition.

\subsection{The permutation group}

For comparison, Hajir's Newton index criterion
\cite[Theorem~2.2]{Hajir} gives containment of \(A_N\) for an
irreducible polynomial if the index has a prime divisor strictly
between \(N/2\) and \(N-2\). The length \(m\) at \(2\) need
not be prime, and for \(k=2\) it equals \(N-2\). We use the
coprime orbit sizes at \(2\) and the cyclic action on the orbit of
odd size.

For \(k=4\) and \(M\ge6\), double transitivity lets us choose two
conjugates whose supports meet in one point. Their commutator is
a \(3\)-cycle.

\begin{proof}[Completion of the proof of Proposition~\ref{prop:source}]
Let \(\Gamma\) be the Galois group of \(g\) over \(\Q\). It is
transitive by irreducibility. Let \(I\) be inertia at \(2\).
Every \(I\)-orbit in \(U\times V\) projects onto each factor with
constant fibre size. Its size is divisible by both \(k\) and \(m\),
hence by \(km\) since \(k\) is a power of two and \(m\) is odd.
Thus \(I\) acts transitively on \(U\times V\). Its action on \(V\)
is cyclic by Lemma~\ref{lem:inertialength}, so any element fixing
one point of \(V\) fixes all of \(V\). The pointwise stabilizer of
\(V\) in \(I\) therefore acts transitively on \(U\).

We claim that \(\Gamma\) is doubly transitive. Declare two roots
equivalent if they belong to the same members of
\(\{\sigma U:\sigma\in\Gamma\}\). The equivalence classes have
equal size by transitivity, and \(U\) is a union of classes. Thus
their size divides both \(N\) and \(k\), and is one. Every root
belongs to the same number of translates. Consequently for any
ordered pair of distinct roots there is a translate containing the
first and omitting the second. Applying the inverse permutation moves the
pair into \(U\times V\), where \(I\) acts transitively.

If \(k=2\), the pointwise stabilizer of \(V\) in \(I\) gives a
transposition. For \(M=4\) we have one from the prime \(3\). Double transitivity supplies
all transpositions by conjugation in either case, proving
\(\Gamma=S_N\).

It remains to consider \(k=4\) and \(M\ge6\), so \(N\ge11\).
Take a nonidentity element \(\tau\) fixing \(V\) pointwise,
and let \(x\) lie in its support \(S\subseteq U\). For a uniform
\(\sigma\) in the stabilizer of \(x\) in \(\Gamma\), double
transitivity gives
\[
 \mathbb E\,|S\cap\sigma S|
 =1+\frac{(|S|-1)^2}{N-1}\le 1+\frac{9}{N-1}<2.
\]
Choose \(\sigma\) with \(S\cap\sigma S=\{x\}\) and put
\(\rho=\sigma\tau\sigma^{-1}\). With composition from right to left,
\[
 \tau\rho\tau^{-1}\rho^{-1}=(x\,\tau(x)\,\rho(x)).
\]
Indeed conjugating \(\rho\) by \(\tau\) replaces only \(x\) by
\(\tau(x)\) in its cycles.

For completeness, double transitivity now puts every pair of roots
in the support of a \(3\)-cycle in \(\Gamma\). Choose a largest set
\(C\), of size at least three, on which \(\Gamma\) contains the full
alternating group fixing the complement pointwise. If \(C\) is
proper, some \(3\)-cycle meets both \(C\) and its complement. If it
uses two points of \(C\), conjugation by \(A_C\) and inversion give
all \(3\)-cycles through its new point and two points of \(C\), since
\(A_C\) is transitive on unordered pairs. These and \(A_C\) generate
the alternating group on the enlarged set. If it uses just one point
\(a\in C\), write it as \((a\,y\,z)\). Conjugating by \(A_C\) gives
\((a'\,y\,z)\) for some other \(a'\in C\). Multiplying the first
cycle by the inverse of the second gives a \(3\)-cycle through
\(a,a',y\), reducing to the preceding case. Both alternatives
contradict maximality. Hence \(\Gamma\) contains \(A_N\), and the odd
permutation from \(3\) gives \(\Gamma=S_N\).
\end{proof}

For even \(M\ge6\), once primitivity is known, there is also a
route through the classification of primitive groups containing a
cycle \cite[Corollary~1.3 and Comment~1]{Jones}. The \(2a\)-cycle
at \(3\) fixes \(2d-1\) points, at least three unless
\(M\equiv2\pmod3\). In that case take an element of inertia at \(2\)
acting on \(V\) as an \(m\)-cycle. Its twelfth power fixes the four
points of \(U\), since every permutation of four points has order
dividing \(12\). It still acts on \(V\) as an \(m\)-cycle because
\(m=2M-5\) is coprime to \(12\). Thus for every even \(M\ge6\) Jones's criterion
gives \(A_N\le\Gamma\). The commutator argument above avoids the
classification of finite simple groups.

For the value of the maximum we will use only primitivity of
this action. For the derivatives we will also use the resulting
absence of proper intermediate fields in the field of a root.
\section{Passing from a point to its value}\label{sec:field}

Partition the roots of the critical factor according to their
values under \(H_p\). The Galois group preserves the partition.
Primitivity leaves only two possibilities, singletons or a single
class. The multiplicity at a critical point rules out the latter
whenever the polynomial has degree less than twice the number of
roots.

\begin{lemma}\label{lem:retention}
Let \(f,h\in\Q[X]\), with \(h\) nonconstant. Suppose \(f\) is
irreducible of degree \(n\ge2\) with primitive Galois action on its
roots. If \(f\mid h'\) and \(\deg h<2n\), then for every root
\(\alpha\) of \(f\) we have \(\Q(h(\alpha))=\Q(\alpha)\).
\end{lemma}
\begin{proof}
Equality of the \(h\)-values is an invariant equivalence relation
on the roots. By primitivity, a collision between distinct roots
forces all values to equal some \(c\). Each of the \(n\) distinct
roots would then be a zero of \(h-c\) of multiplicity at least two.
The degree bound excludes this. Thus \(h(\alpha)\) has \(n\)
distinct conjugates. Its field is contained in \(\Q(\alpha)\)
and has the same degree.
\end{proof}

Here \(2N-\deg H_p=2(M-2)>0\). Thus the lemma separates the
values on the roots of \(g\). This restriction to \(g\) matters,
since the two endpoints have the same value zero.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Every maximizer \(u\) of \(H_p\) lies in \((0,1)\) by
Proposition~\ref{prop:global} and its proof. Thus \(g(u)=0\) by \eqref{eq:pairG}.
Proposition~\ref{prop:source} gives the full symmetric action, and
\(\deg H_p=2M+2<2N\) since \(M\ge3\). The leading coefficient is
\(p_M(1-p_M)>0\). Lemma~\ref{lem:retention} separates all the
critical values on the roots of \(g\), so \(H_p\) has a unique
maximizer. It also gives \eqref{eq:fields}.
The normal closure of the field of a root is the splitting field
of its minimal polynomial. Finally, any common denominator of
\(M+1\) positive probabilities must accommodate \(M+1\) positive
integer numerators. Taking \(w=b\) gives the upper bound on
\(H_{\min}(M)\). Section~\ref{sec:weights} proves minimality
within \(\mathcal A_M\) and characterizes equality in
\(S_b\le10M-3\).
\end{proof}

There are exactly four maximizing frequency pairs, obtained by
choosing the signs of the two coordinates independently.
The degree assertion refers to \(u_*\) and \(D(p)\). The conversion
to a frequency magnitude involves \(\sqrt{-2\log u_*}\).

For the two algebraic quantities the normal closure also
decides whether a formula by radicals is possible.

\begin{corollary}\label{cor:radicals}
For \(p\in\mathcal A_M\), neither \(D(p)\) nor \(u_*\) is
expressible by radicals over \(\Q\).
\end{corollary}
\begin{proof}
An algebraic number expressible by radicals over \(\Q\) has a
normal closure with solvable Galois group. Here both numbers generate the same field,
whose normal closure has nonsolvable group \(S_N\) since \(N\ge5\).
\end{proof}

The obstruction already occurs with four components. In this
smallest case we can write out the stationary factor and see the
step size for changes of the weights.

\begin{example}\label{ex:five}
For \(M=3\) the four variances \(1,2,3,4\) have probabilities
\((4,5,10,4)/23\). From \eqref{eq:pairG},
\[
  g(X)=152X^5+12X^4+147X^3-18X^2-8X-38 .
\]
Thus the degree of the answer is five. The same degree holds if we
add any nonnegative multiple of \(72\) to each weight independently
before normalizing. The next section gives a basis of the quintic
field consisting of \(1\), the maximum and three derivatives.
\end{example}

The quintic illustrates a second question. Which observations
of the maximizing point recover the field if we can measure only
the change in the maximum?

\section{What a redistribution of mass reveals}\label{sec:responses}

\subsection{The observable}
Redistributing mass can change both the profile and its maximizing
point. Uniqueness allows us to compute the first variation from
the profile alone. Centering the powers at their mean will put
the value and all derivatives in the same coordinates.

Let \(p\in\mathcal A_M\) and abbreviate \(u=u_*\).
For \(d\in\R^{M+1}\) with \(\sum d_j=0\) the derivative is
\begin{equation}\label{eq:response}
 \partial_d D(p)=\sum_j d_j\ell_j,\qquad
 \ell_j=u^2\big(u^j-F(u)\big)^2,\qquad
 D(p)=\sum_j p_j\ell_j .
\end{equation}
Indeed, positivity of \(p\) gives \(p+hd\in\mathcal S_M\) for small
real \(h\) of either sign. Any maximizer \(u_h\) of the perturbed profile
converges to \(u\) by compactness, uniform convergence and uniqueness.
The change of the maximum lies between the changes of the profile
at \(u\) and at \(u_h\). The two difference quotients converge to
the same derivative of \eqref{eq:profile} with \(u\) held fixed.
In \(u^2\sum_jd_j(u^{2j}-2F(u)u^j)\) we may add \(F(u)^2\) inside
the parentheses since \(\sum d_j=0\). This gives \eqref{eq:response}
and illustrates the envelope formula \cite[Corollary~4(iii)]{MilgromSegal}.

The matrix with rows \(p,e_1-e_0,\ldots,e_M-e_0\) has determinant
\(\sum p_j=1\). Thus the desired independence is equivalent to that of
\(1,\ell_0,\ldots,\ell_M\). This reformulation lets us test all
putative relations at once. We first isolate the local argument.

\subsection{A restriction on polynomial observations}
Write \(\Z_{(2)}\) for the rationals with odd denominator. A bar
denotes reduction modulo \(2\). Divisibility by powers of \(2\)
is understood coefficientwise in \(\Z_{(2)}[X]\).

If a polynomial observation takes a rational value at a root
of \(g\), subtracting this value leaves a multiple of \(g\).
In our family the leading coefficient vanishes modulo \(2\),
so division by it could introduce denominators. After scaling the
observation to have coefficients integral at \(2\), we show that
the quotient is integral at \(2\) as well. Vanishing to order at
least two at \(1\) forces a factor of the reduced quotient. The
same condition at \(0\) relates its two remaining coefficients.

\begin{lemma}\label{lem:residue}
Let \(g\in\Z_{(2)}[X]\) be irreducible over \(\Q\) of degree \(N\)
with root \(\alpha\), \(\bar g=X^m\) for some \(m>0\),
\(g(0)\ne0\), and \(g'(0)/g(0)\in\Z_{(2)}\).
Let \(R\in\Q[X]\) have degree at most \(N+3\) and vanish to
order at least two at both \(0\) and \(1\).
If \(R(\alpha)\in\Q\), then for every integer \(k\) with
\(2^{-k}R\in\Z_{(2)}[X]\) we have
\[
 \overline{2^{-k}R}=X^m(1+X)^2(A+BX),\qquad
 A,B\in\F_2,\qquad B=\overline{g'(0)/g(0)}\,A.
\]
In particular, when \(m\) is odd, the odd-power part is either
zero or \(X^m+X^{m+2}\). In the former case the entire reduction
vanishes.
\end{lemma}
\begin{proof}
Put \(c=2^{-k}R(\alpha)\in\Q\). Irreducibility gives
\(2^{-k}R=c+gQ\) over \(\Q\), with \(\deg Q\le3\). Both \(c\) and \(Q\) are integral at \(2\).
Otherwise clearing their denominators by a minimal positive power
of \(2\) and reducing gives a nontrivial relation
\(0=c_0+X^m Q_0\), impossible since \(m>0\).
At zero we have \(\bar c=0\) and
\(Q'(0)=-(g'(0)/g(0))Q(0)\). At one, \(\bar g(1)=1\) forces
\((1+X)^2\mid\bar Q\). The degree bound gives the claimed form,
and the derivative at zero relates its two coefficients.
\end{proof}

Equivalently, it suffices to prove the lemma for integer polynomials
with \(k=0\). For any admissible \(k\in\Z\), put \(P=2^{-k}R\) and
choose a positive odd integer \(d\) clearing the denominators of both
\(g\) and \(P\). The pair \(dg,dP\) has the same reductions as \(g,P\).
The degree bounds and the required orders of vanishing are preserved.
The polynomial \(dg\) remains irreducible over \(\Q\) with root
\(\alpha\), its logarithmic derivative at zero is unchanged, and
\(dP(\alpha)\) is rational whenever \(R(\alpha)\) is rational.

For a given observation this is a necessary condition for
rationality. To see why the converse fails, take \(g=X^3+2\),
irreducible by Eisenstein, and put \(J=X^2(X-1)^2\).
The polynomials \(J(X)(X+2)\) and \(J(X)(X+4)\) have the same
nonzero reduction. At \(\alpha^3=-2\) the first has value \(6\)
and the second differs from it by \(2(\alpha^2-2\alpha+4)\),
which is irrational since \(\alpha\) has degree three.
The degree bound also matters. The polynomial \(gJ\) has degree
\(N+4\), vanishes at \(\alpha\) and has reduction \(X^5+X^7\),
outside the form in the lemma for \(m=3\).

When \(m\) is odd the odd powers give a useful test. If they
disappear and the value is rational, the whole reduction must
vanish and we may divide by \(2\) once more.

\subsection{Eliminating the possible relation}
A rational relation in \eqref{eq:basis} would give a rational
linear combination of the \(\ell_j\) with rational value. We allow
arbitrary coefficients in \(\Q\) to test all such relations at once.
The first reduction settles the zero-sum case. Relations involving
the value require successive divisions until a forbidden odd
power appears.

For our \(g\), the reduction in Section~\ref{sec:local} gives
\(m=2r+1\). Only pairs with \(i=0\) contribute to
the first two coefficients of \(G\). For \(j>1\) the coefficients
of \(1\) and \(X\) in \(P_{0j}\) are both \(-1\), whereas
\(P_{01}=2X-1\). Their difference in \(G\) is therefore
\(3w_0w_1\). Using \eqref{eq:pairG} gives
\[
 \frac{g'(0)}{g(0)}=1-\frac{3p_1}{1-p_0}\in\Z_{(2)}
\]
since \(p_1/(1-p_0)=w_1/(S-w_0)\) and \(S-w_0\) is odd.
Also \(S\) is odd and \(\bar F=X^r\). Suppose
\(\sum d_j\ell_j\in\Q\) with some nonzero \(d\in\Q^{M+1}\),
now allowing a nonzero sum. Scale so that \(d_j\in\Z_{(2)}\)
and at least one is a unit. Put \(B(X)=\sum d_j X^j\), \(s=B(1)\).
The polynomial
\begin{equation}\label{eq:observe}
 R=X^2\sum_j d_j(X^j-F)^2
   =X^2\big(B(X^2)-2FB+sF^2\big)
\end{equation}
has degree at most \(2M+2=N+3\), is divisible by \(X^2(X-1)^2\)
and takes the proposed rational value at \(u\).

Since \(\bar R=X^2(\bar B(X^2)+\bar sX^{2r})\) has only even
powers, Lemma~\ref{lem:residue} at \(k=0\) forces \(\bar R=0\).
Thus \(\bar B=\bar s X^r\).
Since \(\bar B\ne0\), \(s\) is a unit. This already excludes
every nonzero rational direction of sum zero. To include the
value itself we divide the relation by \(s\). We now have \(s=1\)
and use \(d,B,R\) for the normalized quantities.
At each step we apply the lemma to \(R/2^k\), which is still
divisible by \(X^2(X-1)^2\). We cancel \(X^2\) only when computing
coefficients. Write \(F=X^r+2E\) and \(B=X^r+2C\). Substitution gives
\[
 R/(2X^2)=C(X^2)-2FC+2E^2 .
\]
The same argument at \(k=1\) gives \(\bar C=0\).
Write \(B=X^r+4U\). We now have
\begin{equation}\label{eq:lift}
 R/(4X^2)=U(X^2)+E^2-2FU .
\end{equation}
Since \(E^2\) has only even powers modulo \(2\), the reduction
of \(R/4\) again has only even powers. The lemma at \(k=2\)
therefore forces it to vanish.
Since \(\bar E(X)^2=\bar E(X^2)\), this gives \(\bar U=\bar E\) and \(8\mid R\).

Write \(E_i=[X^i]E\), and similarly for \(U\). Denote the
even- and odd-power parts of a polynomial by subscripts
\({\rm ev},{\rm od}\). The congruences on the even indices give
\(\bar E_{\rm ev}=X^{r+1}\). Extracting the odd-degree terms in \eqref{eq:lift}
before reducing modulo \(2\) gives
\[
 (R/8)_{\rm od}=X^2\big(E_{\rm ev}E_{\rm od}-(FU)_{\rm od}\big).
\]
Since \(\bar F=X^r\), \(r\) is odd and \(\bar U=\bar E\), we have
\((\bar F\bar U)_{\rm od}=X^r\bar E_{\rm ev}\). Hence
\begin{equation}\label{eq:odd}
 (\overline{R/8})_{\rm od}
 =X^{r+3}(\bar E_{\rm od}+X^r).
\end{equation}
Only exponents \(2r+1,2r+3\) are allowed by the lemma.

For \(M\ge7\), \(r\ge5\) and \(b_1=6\). Hence \(E_1=[X]E\)
is a unit. The term of degree \(r+4<2r+1\) in \eqref{eq:odd}
is impossible. For \(M=4,5,6\) the respective weights
\(b_{r+2}=2,2,6\) give a unit \(E_{r+2}\), hence a forbidden
term of degree \(2r+5\).

It remains to treat the quintic family of
Example~\ref{ex:five}. The odd powers at this stage cancel, so
we will need one further division.

For \(M=3\), \(r=1\). The base vector in Example~\ref{ex:five} gives
\(E=(2-9X+5X^2+2X^3)/23\). Since \(8\mid L\) and \(S\) is odd,
every extension preserves \(p_j\bmod 8\) and \(E_j\bmod4\).
Thus \(\bar E=X+X^2\), so \eqref{eq:odd} vanishes. At \(k=3\)
the lemma forces \(16\mid R\). To test the next reduction we
need just one coefficient. Since \(U(X^2)\) has no odd powers,
\eqref{eq:lift} gives
\[
 [X^7]R=8(E_2E_3-p_2U_3-p_3U_2).
\]
Here \(E_2\) is a unit and \(E_3=p_3/2\equiv2\pmod4\).
The congruence \(\bar U=\bar E\) makes \(U_3\) even.
Since \(p_2\) is even and \(4\mid p_3\), the expression in
parentheses is \(2\bmod 4\). The coefficient of \(X^7\) in
\(R/16\) is therefore odd. This contradicts the degree
bound \(m+3=6\) in the lemma at \(k=4\).
The argument therefore applies to every \(p\in\mathcal A_M\).

This excludes rational relations. To pass from irrationality
of a derivative to generation of the field we return to the
Galois action of Section~\ref{sec:local}.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:response}]
We have proved independence of \(1,\ell_0,\ldots,\ell_M\), hence
of \eqref{eq:basis}. The point stabilizer in \(S_N\) is maximal,
so \(\Q(u)/\Q\) has no proper intermediate field. Each nonzero
rational redistribution gives an irrational element of \(\Q(u)\)
by independence and thus generates the whole field.
\end{proof}

One can also choose the direction to maximize the first-order
increase. A transfer of one unit of mass has \(\ell^1\)-norm
two, which fixes the normalization below. With rational linear
constraints the feasible vertices are rational, and equality of
the responses at two vertices would give a relation of the kind
just excluded.

\begin{corollary}\label{cor:optimal}
The ratio of two linear combinations of \eqref{eq:basis} with
linearly independent rational coefficient vectors generates \(\Q(u)\). Let \(V\ne\{0\}\)
be a real subspace of \(\sum d_j=0\) defined by rational linear
equations. The maximum of \(\partial_dD(p)\) over \(d\in V\)
with \(\|d\|_1\le2\) is positive, attained at a unique rational
vertex, and generates \(\Q(u)\).
\end{corollary}
\begin{proof}
Independence gives a nonzero denominator and excludes a rational
ratio. The absence of proper intermediate fields gives the first claim.
For the second assertion the feasible set is a symmetric rational
polytope. It contains a nonzero rational direction and its opposite,
so the maximum is positive. Two different maximizing vertices
would give a nonzero rational difference with zero derivative.
Thus the maximizing face consists of one vertex. Apply
Theorem~\ref{thm:response} at this vertex.
\end{proof}

Thus the optimizing direction is unique even though the objective
is linear. Rational constraints ensure rational vertices.
For arbitrary real directions the derivative has a kernel of
dimension \(M-1\) on the tangent space. In Example~\ref{ex:five}
every field element is a unique rational combination of \(1\),
the maximum and the three coordinate derivatives.

\section{Sharp stability within one congruence class}\label{sec:stability}

All the arithmetic above concerns individual laws. To compare
two laws, normalize the powers at a fixed frequency to the unit
interval. The two variances share a contribution from the common
part of the laws. Its variance cancels, but its mean remains in
the bound and will determine when equality is possible.

\begin{lemma}\label{lem:variance}
Suppose \(Y\) is a function on a finite set with values in \([0,1]\)
and \(\tau=\TV(p,q)\). Then
\[
  |\Var_pY-\Var_qY|\le\beta(\tau).
\]
If \(0<\tau\le1/2\) and \(r\) is the mean of \(Y\) under the
normalized common part of \(p,q\), the bound improves to
\(\tau(1-\tau)(1-2r(1-r))\).
\end{lemma}
\begin{proof}
For a probability law \(A\) write \(m=\E_A Y\). We use the
bounded-variance inequality \(\Var_A Y\le m(1-m)\)
\cite{BhatiaDavis}, immediate here from \(Y^2\le Y\).
In particular every variance lies in \([0,1/4]\), which suffices
for \(\tau>1/2\). The case \(\tau=0\) is immediate.

Let \(0<\tau\le1/2\), put \(\lambda=1-\tau\), and write
\(p=\lambda R+\tau P,\ q=\lambda R+\tau Q\), with
\(\lambda R_j=\min(p_j,q_j)\). Define
\[
 \Phi_r(A)=\Var_A Y+\lambda(m-r)^2,\qquad r=\E_RY .
\]
Expanding the two variances cancels the common term
\(\lambda\Var_RY\), leaving the difference
\(\tau(\Phi_r(P)-\Phi_r(Q))\). Since \(2\lambda\ge1\),
\begin{align*}
 0\le\Phi_r(A)
 &\le\lambda\big(2m(1-m)+(m-r)^2\big)\\
 &=\lambda\big(1-2r(1-r)-(1-m-r)^2\big).
\end{align*}
The claimed estimate follows by taking the length of this interval.
\end{proof}

If \(0<r<1\) and \(0<\tau\le1/2\), the variance difference in
absolute value is strictly less than \(\beta(\tau)\). Equality
with \(\beta(\tau)\) is possible when \(r\) is an endpoint.

The bound \(\beta(\tau)\) also follows from the sensitivity of
empirical variance under replacement of one block of observations
\cite[Proposition~III.1]{RameshwarTandon}. For rational \(p,q\) with
common denominator \(n\) and \(0<\tau<1/2\), match \(n\min(p_j,q_j)\)
copies of each \(Y_j\). Assign each matched observation to a separate
user and the remaining \(k=n\tau\) observations in each sample to
one further user. If the samples differ, only that user's block
changes. With divisor \(n\) the bound is \(k(n-k)/n^2=\tau(1-\tau)\). Continuity extends
it to real weights. For \(\tau\ge1/2\) the variance bound \(1/4\)
suffices. The common mean also enters the block argument
\cite[Lemmas~III.1--III.2 and Appendix~B]{RameshwarTandon}.
Keeping \(r\) explicit in our bound lets us determine the equality
cases for the Fourier maximum below.

In particular, replacing one observation out of \(n\ge2\) gives
the sharp bound \((n-1)/n^2\) \cite[eq.~(60)]{DOrazio}. This
agrees with \cite[Table~1]{Liu} after changing the divisor from
\(n-1\) to \(n\). Replacing a zero by a one in an all-zero sample
attains the bound.

For a Bernoulli variable with success probability \(x\), the variance
\(x(1-x)\) is half the Tsallis entropy of order two. The ball
bound follows from \cite[Theorem~3.1, (7)]{HansonDatta} in
dimension two. Hanson and Datta \cite[Sec.~6.1, (30) and
footnote~4]{HansonDattaFlow} trace the fixed-distance estimate
to Zhang. Indeed, if \(|x-y|=\tau\), then
\(|x(1-x)-y(1-y)|=\tau|1-x-y|\le\tau(1-\tau)\), with equality
at \(x=0, y=\tau\). Maximizing over \(\tau\le\varepsilon\) gives
\(\beta(\varepsilon)\). Both bounds also follow from
\cite[Theorem~1 and Corollary~2]{Pinelis} with \(f(x)=x^2/2\),
since the corresponding entropy is \(x(1-x)-1/2\).

\subsection{The complete simplex}
At fixed \(0<u<1\), normalize the range of the powers by putting
\[
 Y_j=\frac{u^j-u^M}{1-u^M},\qquad
 H_p(u)=u^2(1-u^M)^2\Var_pY .
\]
The derivative of \(u(1-u^M)\) changes sign at
\(u_0=(M+1)^{-1/M}\), giving
\[
 \max_{0\le u\le1}u^2(1-u^M)^2=C_M .
\]
Lemma~\ref{lem:variance}, monotonicity of \(\beta\), and the bound
on a difference of maxima by the uniform distance give the upper
bound in \eqref{eq:modulus}. It is attained at
\begin{equation}\label{eq:ends}
 q=e_0,\qquad p=(1-t)e_0+t e_M .
\end{equation}

The equality cases explain why positive probabilities require
a limiting argument. Interchange \(p,q\) if necessary to have
\(D(p)\ge D(q)\). For \(0<\varepsilon<1/2\) equality requires
\(\tau=\varepsilon\), \(u=u_0\) at the larger maximum, and
\(r\in\{0,1\}\). Equality in the proof of Lemma~\ref{lem:variance} forces
\(\Phi_r(Q)=0\) and \(\E_PY=1-r\). Thus the common law \(R\)
and \(Q\) are supported at one endpoint, and \(P\) at the other,
since only the endpoints give \(Y_j\in\{0,1\}\).
This yields \eqref{eq:ends} and its reflection.

For \(\varepsilon\ge1/2\) equality requires
\(D(p)=C_M/4\) and \(D(q)=0\). At the larger maximum the squared
range must be \(C_M\) and the normalized variance must equal
\(1/4\). Hence \(u=u_0\), \(Y^2=Y\) almost surely under \(p\)
and \(\E_pY=1/2\), giving \(p=(e_0+e_M)/2\). The other law must
be a vertex, since distinct powers differ in the interior.
The distance to either endpoint vertex is \(1/2\), and the distance
to any \(e_j\) with \(0<j<M\) is \(1\). At zero radius any identical pair works.

\subsection{Approximating a law and approximating a pair}
We next recover the same supremum using only the congruence
class. Fix \(M\ge3\) and the vector \(b\) and modulus \(L\) of
\eqref{eq:sourceclass}. For a single target
\(\theta\in\mathcal S_M\), rounding down in units of \(L\)
keeps the prescribed residues. The positive base vector makes
the approximation valid even on the boundary.

\begin{proposition}\label{prop:density}
For each integer \(n\ge1\), normalize \(w_j=b_j+L\lfloor n\theta_j\rfloor\)
to \(p=w/S\). Then \(S\le S_b+nL\),
\(\TV(p,\theta)\le M/n\) and
\(|D(p)-D(\theta)|\le C_M\beta(M/n)\).
\end{proposition}
\begin{proof}
Since \(0<b_j\le L\), the errors
\(\eta_j=w_j/L-n\theta_j\) satisfy \(|\eta_j|\le1\).
We have \(n(p-\theta)=\eta-(\sum_j\eta_j)p\).
If \(p\ne\theta\), put \(A=\{j:p_j>\theta_j\}\).
Both \(A\) and its complement are nonempty, so
\[
 n\TV(p,\theta)
 =(1-p(A))\eta(A)-p(A)\eta(A^c)
 \le(1-p(A))|A|+p(A)|A^c|\le M ,
\]
where \(\eta(A)=\sum_{j\in A}\eta_j\).
The denominator bound follows by summing the weights and the
value bound follows from the estimate on the complete simplex.
\end{proof}

The factor \(M\) comes from the size of a proper subset of the
\(M+1\) indices. This proves density with an explicit error
bound. Approximating two laws separately might exceed the allowed
radius. A common denominator and a transfer of whole multiples of
\(L\) between endpoints keep the pair within the constraint.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:modulus}]
For each integer \(n\ge1\) put \(U=S_b+nL\), \(k=\lfloor nt\rfloor\) and take
\[
 q_n=\frac{b+nLe_0}{U},\qquad
 p_n=q_n+\frac{kL}{U}(e_M-e_0).
\]
The added multiples of \(L\) in \(p_n\) are \(n-k\) and \(k\)
at the two endpoints. Thus both laws belong to \(\mathcal A_M\) and
\(\TV(p_n,q_n)=kL/U\le t\). They converge to the pair
\eqref{eq:ends}, so continuity gives the same supremum.
The equality cases above exclude its attainment at positive radius
in the positive class. Finally \(\beta(\varepsilon)\le\varepsilon\)
and \(\beta(\varepsilon)/\varepsilon\to1\) as
\(\varepsilon\downarrow0\). This proves optimality of the Lipschitz
constant on each stated domain.
\end{proof}

The laws \(q_n\) approach a vertex, where the variance is zero.
For every finite \(n\), \(D(q_n)\) has degree \(2M-1\) and the
independence in \eqref{eq:basis} holds at \(q_n\).

\begin{corollary}\label{cor:small}
For each \(M\ge3\), positive values of degree \(2M-1\) occur
arbitrarily close to zero in \(\mathcal A_M\), with all the
independence assertions of Theorem~\ref{thm:response}.
\end{corollary}
\begin{proof}
Use \(q_n\to e_0\) above and \(D(e_0)=0\). The positive mass
\(b_1/(S_b+nL)\) at index \(1\) tends to zero, so even the
reduced common denominators are unbounded.
\end{proof}

Thus even a very small positive maximum can generate a field of
the prescribed degree. The approach to zero costs increasingly
large denominators.

\section{Conclusion and scope}\label{sec:scope}
The same variance profile answers three questions. Its interior
stationary equation determines the field of the maximizing point,
and multiplicity prevents a loss of degree at the maximum.
The endpoint zeros constrain the first variations, and successive
reductions at \(2\) exclude rational relations for our weights. The absence
of intermediate fields then gives full recovery from any nonzero
rational redistribution. Finally, the range of the profile's
underlying random variable and the common part of two laws give
the sharp modulus \eqref{eq:modulus}.

The denominator has a linear lower bound by positivity.
The equality cases in Theorem~\ref{thm:main} give
\(\limsup_{M\to\infty}S_b/M=10\). Thus the leading coefficient
cannot be lowered within our congruence family. A general formula
for \(H_{\min}(M)\) over all admissible laws and the value of
\(\limsup_{M\to\infty}H_{\min}(M)/M\) remain open.
The uniqueness and field conclusions use the specified congruences.
The modulus on the full simplex needs
neither these congruences nor a curvature assumption. It controls
the value under changes in the mixing law. The location of the
maximizer and the numerical cost of approximating the value require
separate analysis.

\section*{AI-assisted preparation}\addcontentsline{toc}{section}{AI-assisted preparation}
AI assistance was used in mathematical exploration, proof development
and critique, literature searches, drafting and algebraic diagnostics.
The proofs are analytic and do not rely on numerical or exhaustive
certificates.

\end{document}